\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,xcolor,hyperref}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\hypersetup{colorlinks=true,urlcolor=blue}
\allowdisplaybreaks[2]
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}
\begin{document}
\section{Viterbo’s Inequality for Centrally Symmetric Four-Polytopes with Five Pairs of Facets: Strictness and Sharp Stability}
\begin{abstract}
We prove the strict Viterbo volume--capacity inequality for the Ekeland--Hofer--Zehnder capacity of every centrally symmetric convex four-polytope with exactly five pairs of opposite facets. For the normalized ratio \(R=c_{\mathrm{EHZ}}(K)^2/(2\operatorname{vol}_4 K)\) above \(1-1/2000\), the distance to a centered parallelotope is at most \(1+30\sqrt{1-R}\); the constant is 60 when comparators are restricted to dilated linear symplectic images of a square times its polar. A family of truncated parallelotopes shows that the supremum of \(R\) is one and that the exponent \(1/2\) is optimal. We supply exact-integer certificates for the two finite interval checks in the proof.
\end{abstract}
\subsection{1. Result}

Let \(K\) be a centrally symmetric convex polytope with nonempty interior in standard symplectic four-space. Put \[
 R=\frac{c_{\rm EHZ}(K)^2}{2\operatorname{vol}_4 K}.
\] After centering, let \(d_\Box\) be the infimum of \(\lambda\ge1\) for which \(Q\subset K\subset\lambda Q\) for a centered parallelotope \(Q\). The linear maps in this distance are unrestricted.

\textbf{Theorem 1 (computer-assisted).} For exactly five opposite facet pairs, \(R<1\). If \(R>1-1/2000\), then \[
 d_\Box-1\le 30\sqrt{1-R}.
\] The estimate holds with 60 in place of 30 when the comparison bodies are restricted to dilates of linear symplectic images of a square times its polar in conjugate planes. The supremum of \(R\) is one. The exponent \(1/2\) cannot be increased, even locally as \(R\) tends to one.

Combined with {[}2, Theorem 1.1(b){]}, this proves the inequality for at most ten facets in dimension four under central symmetry. Equality in this larger class requires the parallelotope in {[}2{]}. We impose no relation on the five maximal minors. Our proof works with pair and triple tests only for the upper bound. Two short integer programs supplied with the paper are part of the proof.

\subsection{2. Reduction}

Normalize the capacity to 4 by dilation. Write \(K=\{x:|\langle y_i,x\rangle|\le1,\ 1\le i\le5\}\), \(Y=(y_i)\) and \(W=Y^{\mathsf T}JY\), where \(J\) represents the symplectic form. By {[}1, Corollary 1.2{]} in the normalization {[}2, (2.1){]}, \[
 \max_{\pi,\epsilon,\alpha}
 \sum_{j<k}\alpha_{\pi(j)}\alpha_{\pi(k)}
 \epsilon_{\pi(j)}\epsilon_{\pi(k)}W_{\pi(j),\pi(k)}
 =\tfrac14. \tag{1}
\] The maximum uses permutations, signs and the probability simplex. Indeed insert signed weights \(\epsilon_i\alpha_i|y_i|/2\) on the unit normals and reverse order if necessary. Thus every magnitude is at most 1. On any triple all summands can be made nonnegative by putting one index first, choosing the other signs, then ordering those two indices. For magnitudes \(b,c\) incident at a vertex and opposite edge \(a\), this gives \[
 a\le b(1-c)+c(1-b)+2\sqrt{bc(1-b)(1-c)}
 \quad\text{if } b+c>1. \tag{2}
\] Indeed for masses \(w,u,v\ge0\) the form \((w+u+v)^2-4w(bu+cv)-4auv\) is nonnegative. Take \(u=\sqrt{c(1-c)}\), \(v=\sqrt{b(1-b)}\) and \(w=(2b-1)u+(2c-1)v\). The last number is positive for interior \(b,c\) with \(b+c>1\) by monotonicity of \((2t-1)/\sqrt{t(1-t)}\). Substitution gives (2). Boundary values follow by decreasing the magnitudes slightly. The right side is nonincreasing in each variable on this region, as is seen by writing \(b,c\) as squared cosines of angles in \([0,\pi/2]\) and the right side as the squared sine of their sum. We also use \[
 b+c\le1+\sqrt{1-a},
\] by taking \(u=v=1\) and minimizing in \(w\).

Let \(m_i=|\operatorname{Pf}(W_{\widehat i})|=|\det Y_{\widehat i}|\) and \(M=\max m_i>0\). For independent uniforms \(U_i\) on \([-1,1]\) let \(f\) be the density of \(\sum m_i U_i\). If \(M=m_5\), put \(\ell=\Pr(|\sum_{i\le4}m_iU_i|>M)\). Then \[
 R=\frac1{4f(0)}=\frac{M}{2(1-\ell)}. \tag{3}
\] Indeed the first four slab coordinates have Jacobian \(M\) and the fifth functional has absolute coefficients \(m_i/M\) by Cramer's rule. The density identity follows by averaging against the fifth uniform. The identity in terms of widths works with any positive distinguished width in place of \(M\).

We may upper bound \(R\) by increasing any widths. We may also replace a pair of widths by another whose maximum and sum are no smaller. To prove these rules, convolution with an even unimodal probability density preserves central interval probability comparisons by integrating its central interval averages in layers. A point mass at zero is allowed by a limit. For two widths \(a\ge b\) with sum \(s\), the probability of lying outside \([-h,h]\), \(0\le h\le s\), is \(1-h/a\) for \(h\le a-b\) and \((s-h)^2/(4ab)\) afterwards. It increases with \(a\) at fixed sum. Coordinatewise increases also spread the distribution, by the one-uniform comparison. These operations realize the asserted pair comparison by first increasing coordinates up to the new sum without exceeding the new maximum and then spreading at fixed sum. Passing to density at zero proves the rules. In particular for \(M\le1.196\) we have \(R\le96M/115<1-1/2000\). For five equal widths \(M\) the central density is \(115/(384M)\), by inclusion-exclusion on the unit cube at total coordinate sum \(5/2\).

Reorder the four indices different from 5 so that the two largest of the three matching products in the Pfaffian form the cross edges of a square. For \(M>1.196\) their contributions agree in sign, since otherwise the absolute value is at most the largest product, at most one. Up to sign switches the matrix has upper triangle \[
 W=\begin{pmatrix}
 0&r&X&Y'&p_1\\
 &0&Z&-W'&p_2\\
 &&0&s&q_1\\
 &&&0&q_2\\
 &&&&0
 \end{pmatrix}_{\rm skew},\qquad X,Y',Z,W'\in[0,1].
\] Here \(r,s,p_1,p_2,q_1,q_2\) are signed. The two leading products are positive in magnitude and the sign around the square permits these switches. Thus \(M=XW'+Y'Z+rs\). The remaining four magnitudes in order are \[
\begin{aligned}
 &|sp_2+Zq_2+W'q_1|,\quad |sp_1+Xq_2-Y'q_1|,\\
 &|rq_2-Y'p_2-W'p_1|,\quad |rq_1-Xp_2+Zp_1| .
\end{aligned} \tag{4}
\] Put \(S=4-X-Y'-Z-W'\).

\subsection{3. The neighborhood of the extremal square}

Suppose \(0<S\le1/32\). Relabel within the square, taking the two rows on the side containing a largest fifth-edge magnitude and putting it first. We can arrange \(p_1\ge p_2\ge0\) and the displayed signs. Indeed after making the first two fifth edges nonnegative, one column has equal cross signs and the other opposite signs. Put the equal column first and switch the two columns individually. Write \[
 (X,Y',Z,W')=(1-Sa,1-Sb,1-Sc,1-Sd),
 \quad i=a+c,\ j=b+d,\ k=a+b,\ l=c+d.
\] Thus \(i+j=k+l=1\). By (2), \(|r|/S\) is at most \((\sqrt a+\sqrt c)^2\) and \((\sqrt b+\sqrt d)^2\). Similarly \(|s|/S\) is at most \((\sqrt a+\sqrt b)^2\) and \((\sqrt c+\sqrt d)^2\). Consequently \[
 |r|\le S r_0,\quad |s|\le S s_0,\qquad
 r_0=2\min(i,j),\quad s_0=\min(2k,2l,\tfrac12+\sqrt{ij}).
\] For the last bound average the two estimates and apply Cauchy--Schwarz. Since \(ad+bc\le ij\), \[
 M\le 2-S L,\qquad L=1-(ij+r_0s_0)/32\ge123/128. \tag{5}
\] We may decrease \(L\) to a positive lower bound in this formula.

\subsubsection{Coordinates that stay bounded as the square degenerates}

Use \(p=\max(p_1,1/2)\), \(P=1-p\), and put \[
 H=S+\sqrt{SP},\quad z=S/H,\quad T=(1-z)^2,\quad
 u=\min(2,(p-p_2)/H)
\] when \(p_1\ge1/2\). When \(p_1<1/2\) use \(u=0\) and keep the other definitions. Thus \(0\le u\le2\), \(p_1\le p\), \(p_2\le p-Hu\), and \[
 HT=Pz,\qquad Pz^2\le T/32,\qquad
 H\le\min(5/32,1/(32z)).
\] Set \(v_\nu=(|q_\nu|-P)_+/H\). The bound (2) for the first cross column gives \[
 v_1\le za+2\sqrt{apT},\qquad
 v_1\le u+zc+2\sqrt{cp(T+zu)}. \tag{6}
\] In fact for true first magnitude \(p\ge1/2\) the two incident magnitudes \(1-Sa,p\) give \(|q_1|\le P+Sa+2\sqrt{SapP}\). The second row uses \(p-Hu\) if unclipped, with \(p-Hu\ge3/16>S\). If clipped, the first bound is at most \(z+2(1-z)\le2\) so the second still holds. If \(p_1<1/2\) both \(v_\nu\) vanish. The second column obeys (6) with \(b,d\) replacing \(a,c\).

Here are bounds convenient for a small interval calculation. Write \(C_0=pT\), \(C_1=p(T+zu)\), \(m=\max(i,j)\) and define \[
\begin{aligned}
 B(x)=\min\big(&zk+2\sqrt{kC_0},\ u+zl+2\sqrt{lC_1},\\
 & (zx+u)/2+\sqrt{x(C_0+C_1)}\big),\\
 V=\min\big(&zk+2\sqrt{2kC_0},\ 2u+zl+2\sqrt{2lC_1},\ B(i)+B(j)\big),\\
 v&=\min(V,B(m)),\qquad Q=P+Hv .
\end{aligned} \tag{7}
\] Then \(v_1+v_2\le V\), \(\max(v_1,v_2)\le v\). These follow by summing within each row or averaging within a column in (6), using Cauchy--Schwarz. In particular both \(|q_\nu|\le Q\).

\subsubsection{Two pair comparisons}

We use fixed bounds \(E,F,G,I\) on each small box in the five variables \((z,u,i,k,p)\). The following choices suffice. Take \[
\begin{aligned}
 E&\ge\min\big(-u-zj(p-Hu)+zr_0 Q,\ 2T/z-zL\big),\\
 F&\ge\max(1,V+zs_0p),\\
 J_0&=\min\big((2i-1)_+,|2k-1|\big),\\
 G&\ge\big(z[pJ_0+r_0(2P+HV)]-E\big)_+,\\
 I&\ge\min\big(F,(2v+z[2s_0p+mQ]-F)_+\big).
\end{aligned} \tag{8}
\] The chosen \(E,F\) on the right are the same constants as on the left. In (3) we may replace the last pair of (4) by \((A,HG)\), the first by \((B_*,HI)\) and \(M\) by \(2-SL\), where \[
 A=2p+HE,\qquad B_*=2P+HF .
\] To see this for the last pair, its first member is bounded by \(2p-Hu-Sj(p-Hu)+Sr_0 Q\) and by \(M\). Its second is at most \(p+Sr_0 Q\). The first bound before minimization is at least \(p+Sr_0 Q\) since \(2H+S\le11/32<p\). The second member is also at most \(M\). Thus \(A\) bounds the maximum. For the sum, maximize \[
 W'p_1+Y'p_2+|Zp_1-Xp_2|
\] over the square \([0,p]^2\). The values at corners with one zero are at most \(2p\). At \((p,p)\) the value is \(2p+Sp(|a-c|-j)\le2p+SpJ_0\), since \(|a-c|-j=\max(2a-1,2c-1)\). Add \(|r|(|q_1|+|q_2|)\) and use (8).

For the first pair of (4), the maximum is at most \(2P+HV+Ss_0p\). Without the \(s\) terms, the sum of absolute values is the larger of the absolute sum and absolute difference. It is at most \(2Q+Sm Q\) because \(|Z-X|\le Si\) and \(|W'-Y'|\le Sj\). Restore at most \(2Ss_0p\) and also bound the sum by \(2B_*\). This proves the second comparison.

\subsubsection{The probability estimate}

For the enlarged widths let \(\ell_*\) be the two-sided tail beyond \(2-SL\) of the sum with the other four widths. Condition on the variables with widths \(HG,HI\). The upper tail for two uniforms of widths \(A,B_*\) is bounded by the area of a right triangle divided by \(4AB_*\). Doubling by symmetry gives \[
 \ell_*\le\frac{H^2}{4AB_*}
 \left[(E+F+zL)_+^2+\frac{G^2+I^2}{3}\right].
\] Here \(\mathbb E(x+Y)_+^2\le x_+^2+\mathbb E Y^2\) for centered \(Y\), by considering the two signs of \(x\). The following finite check, detailed in §5, uses the identity \(z B_*/H=2T+zF\). \[
 3(E+F+zL)_+^2+G^2+I^2
 <6 A(2T+zF)\frac{99L}{100}. \tag{9}
\] Therefore \(\ell_*\le0.99 SL/2\) and (3) gives \[
 1-R\ge SL/200\ge S/220. \tag{10}
\]

\subsection{4. Outside the square neighborhood}

If \(S>1/32\), we get \(R\le1-1/2000\) by the second finite check in §5. We give the certificate rules first. Choose \(X\) largest among the four cross magnitudes and \(Y'\ge Z\) by a symmetry of the square. We still have \(|rs|\le\min(XW',Y'Z)\). We may take \(r\ge0\) by negating the entire matrix and changing the signs at indices 3 and 4 if necessary. We take \(q_2\ge0\) by switching index 5. This leaves 16 sign choices for \((s,p_1,p_2,q_1)\), with zeros allowed in either sign.

Suppose intervals enclose the ten magnitudes. Take the upper endpoint of the signed expression \(M=XW'+Y'Z+rs\) as \(a\) and upper bounds for the absolute values (4), each capped by \(a\), sorted as \(b\ge c\ge d\ge e\). All of these letters are local to this section. By §2 we need only bound \(R\) at these enlarged widths. If \(a\le1.196\) we are done. Otherwise set \(t=b+c+d+e-a\). For \(a<1.999\) it suffices to bound the two-sided tail by \[
 \ell\le(2-a-1/1000)/2,
\] since then \(R\le a/(a+1/1000)\le1-1/2000\).

The tail vanishes for \(t\le0\). For \(t>0\) the two-sided simplex bounds from the two and three largest random widths are \(t^2/(4bc)\) and \(t^3/(24bcd)\) when their denominators are positive. To see this, fix coordinates not used in a bound at their most favorable endpoints for the upper tail. Integrate the gaps of the remaining coordinates from their upper endpoints over the positive simplex of total gap at most \(t\), and double by symmetry. With all widths positive, the exact result by inclusion-exclusion is \[
\begin{aligned}
 192bcde\,\ell
 &=t^4-\sum_{x\in(b,c,d,e)}(t-2x)_+^4\\
 &\quad+\sum_{\{x,y\}\subset(c,d,e)}(t-2x-2y)_+^4 .
\end{aligned} \tag{11}
\] The indices have multiplicity. Terms for pairs containing \(b\) vanish since \(c+d\le a+b\), and all higher terms vanish. If necessary we first enlarge zero widths to one unit of the calculation and recompute \(t\). For \(t>0\) already \(b,c>0\).

\subsection{5. Reproducible finite checks}

The supplied sources are complete. They cover boxes of real numbers, including common endpoints. No inference from testing grid points is used. Both programs terminate with nonzero exit status on a box that still needs subdivision after splitting is exhausted. A square root is only an initial guess for an integer upper bound, checked by squaring and incrementing until sufficient. The execution commands and all per-sign counts are in the source archive.

\textbf{Inner check, corner.cpp.} Start with \(z,i,k\in[0,1]\), \(u\in[0,2]\), \(p\in[1/2,1]\). When the lower endpoint of \(z\) exceeds \(1/8\), raise the lower endpoint of \(p\) using \(Pz^2\le T/32\). Discard empty boxes. Use the upper bounds for \(H\) just above (6), including \(Pz/T\) when available. Compute upper endpoints for (7) and for \(r_0,s_0\), and fix one lower value of \(L\) by (5), using \(ij\le1/4\). This value is used throughout the box, including on the left in (9). It is at least \(123/128\).

Compute one pair of constants \(E,F\) using upper endpoints of the first two right sides of (8). In the second alternative for \(E\), \(2T/z\) is bounded above with the lower endpoint of \(z\). At zero denominator the code uses a sentinel 100. This alternative is then inactive because the first upper bound is less than 100. The same convention in bounding \(H\) leaves the bound \(5/32\) available. Now take upper endpoints for the two remaining right sides of (8) with the chosen \(E,F\) fixed even in subtractions. Use \(2\inf p-\sup H\,(-E)_+\) as a lower bound for \(A\). Check (9) by an upper bound left and a lower bound right. Otherwise bisect the longest splittable side in order \((z,u,i,k,p)\) with weights \((5,3,2,3,3)\), breaking ties by first occurrence.

The unit is \(2^{-22}\). Products of nonnegative quantities are rounded up by mul and down by down. Division quo rounds up. In particular \(p-Hu\) has a positive lower bound even with the coarsest box. All products fit signed 64-bit integers. For instance \(V\le4\), \(v\le3\), \(Q<1.1\), \(|E|\le4\), \(F\le5\), \(G\le7\), \(I\le5\) bound the final comparison with ample room. Quotients of very small denominators are taken only before a minimum, and the nested quotient in the tightening step has first denominator above \(1/8\). The check takes \textbf{96,211 nodes}.

\textbf{Outer check, outer.cpp.} For each sign choice start with all ten magnitudes in \([0,1]\). The unit is \(1/K_0\) with \(K_0=4096\). The table red applies (2) to the lower endpoints of two edges, rounding the resulting upper bound up. Visit all ten triangles with each of the three choices of output edge. Enforce the cross order bounds, discard empty intervals and impossible product orderings, and return success if the whole box satisfies \(S\le1/32\). Evaluate (4) and the leading Pfaffian by interval products, using the signs above. Discard a box when a lower bound on another absolute Pfaffian exceeds the leading upper endpoint. Apply §4. If necessary, split as in the inner check, with weights 5 on the cross edges, 3 on \(r,s\) and 2 on the fifth edges. The variable order is \[
 X,Y',Z,W',|r|,|s|,|p_1|,|p_2|,|q_1|,|q_2|.
\] Products have unit \(1/N\) with \(N=K_0^2\). In these integer units the allowance is \(D=2N-a-\lceil N/1000\rceil\). The last test in (11) compares its right side in integer units to \(\lfloor 96bcde/N\rfloor D\), rounding conservatively. The division is done before multiplying by \(D\). For the tail checks \(a<2N\) and \(t\le6N\), so even \(8(6N)^4\) fits signed 128-bit arithmetic. Each product sum in the Pfaffians is bounded by \(3N\) and fits signed 32-bit arithmetic. The table radicand is bounded by \(4K_0^4\) in signed 64-bit arithmetic. All \textbf{327,896,704 nodes} over the 16 choices pass.

\subsection{6. Geometry and optimality}

Write \(p_{\max}=\max|p_i|\) and \(q_{\max}=\max|q_i|\) for the two row and column magnitudes. The triangle estimate after (2) shows \(p_{\max}+q_{\max}\le1+\sqrt S\). For \(0\le S\le1/32\) we have \(|r|,|s|\le S\), including at zero by (2). Comparing (4) to the same expressions with unit cross magnitudes and \(r=s=0\), we obtain \[
 \sum_{\nu=1}^4m_\nu\le (2+3S)(p_{\max}+q_{\max}).
\] Indeed at the unit square use \(|x+y|+|x-y|=2\max(|x|,|y|)\). The cross changes cost at most \(S(p_{\max}+q_{\max})\) and the internal terms cost at most twice this bound. Since \(M\ge2-S-S^2\), the support of the fifth functional on the first four slabs is at most \[
 \frac{(2+3S)(1+\sqrt S)}{2-S-S^2}\le 1+2\sqrt S.
\] At \(S=0\) the fifth slab is redundant, impossible for a genuine fifth facet pair. This proves strictness. For \(R>1-1/2000\) the outer check and the small-\(M\) bound force the inner case. Scaling the parallelotope of the first four slabs down by \(1+2\sqrt S\) proves the distance estimate by (10).

There is also stability with respect to the actual equality orbit. Denote the first four slabs' parallelotope by \(P_4\), and let \(H_0\) be the four-by-four pairing matrix with \(r=s=0\) and unit cross magnitudes in the indicated signs. With \(W_4\) the actual matrix set \[
 D=H_0^{-1}(W_4-H_0),\qquad T_0=(I+D)^{-1/2}.
\] The absolute row and column sums of \(D\) are bounded by \(2S\) since those of \(H_0^{-1}\) are one. We have \(D^{\mathsf T}H_0=H_0D\). The binomial series thus gives \(T_0^{\mathsf T}W_4 T_0=H_0\). Both \(T_0\) and its inverse have absolute column sums at most \((1-2S)^{-1/2}\le1+2S\), by bounding the absolute coefficients of the square root by those of the inverse square root. Change the four normal columns by right multiplication by \(T_0\) and call the resulting parallelotope \(P_0\). This gives \[
 (1+2S)^{-1}P_0\subset P_4\subset(1+2S)P_0 .
\] Now \(P_0\) is a linear symplectic image of \([-1,1]^2\) times its planar polar in conjugate planes. Indeed its normal basis has the same pairing matrix as the two coordinate vectors in the first plane and the sum and difference of the coordinate vectors in the second, with signs adjusted for convention. The map between the normal bases is symplectic, hence so is its inverse transpose. In the original capacity normalization, therefore, \[
 \frac{P_0}{(1+2S)(1+2\sqrt S)}\subset K\subset (1+2S)P_0 .
\] Since \((1+2S)^2(1+2\sqrt S)\le1+4\sqrt S\) on this interval, even the distance restricted to dilated symplectic images of that product is at most \(1+60\sqrt{1-R}\).

\clearpage \subsubsection{Sharpness of the distance exponent}

For sharpness take \(0<h<1/4\), \(w=1-h^2\), \(r=s=0\), all four cross magnitudes \(w\) and all four fifth entries \((1+h)/2\) positive in the displayed normal form. Such a matrix is realizable since the first four vectors give a nondegenerate alternating form, identifiable with the standard one by a symplectic basis, and the four pairings specify the last vector. In the first four slab coordinates the body is the cube with \[
 |x_1+x_3|\le 2(1-h)
\] after independent sign changes, by (4). All facets are genuine. In (1), if the fifth mass is \(t\), the absolute-value upper bound is \[
 \frac{1-h^2}{4}(1-t)^2+\frac{1+h}{2}t(1-t)\le\frac14.
\] Equality is attained on a triple using one row and one column with equal masses and \(t=h/(1+h)\). Thus the normalization is exact. Here \(M=2w^2\) and the two-sided loss is \(h^2\), giving \(R=1-h^2\).

In the same coordinates the polar \(P_*\) is the convex hull of \(\pm e_i\) and \(\pm(e_1+e_3)/(2(1-h))\). If \(P_*\subset Q^\circ\subset(1+\delta)P_*\), the middle polytope has four generating pairs. For \(\delta<1/6\), for each \(i\) choose a signed generator with \(i\)th coordinate at least 1. On dividing by \(1+\delta\), the mass off \(e_i\) in any convex decomposition in \(P_*\) is at most \(3\delta/(1+\delta)\) since all other vertices have \(i\)th coordinate at most \(2/3\). These are four different pairs since the mass at the chosen vertex exceeds \(1/2\). Indeed, use a single decomposition and its sign reversal for opposite generators. Using the same pair twice would require mass greater than half on two distinct vertices in one decomposition. Every generator therefore has absolute coordinate sum in direction \(e_1+e_3\) bounded by \[
 (1+\delta)+3\delta\left(\frac1{1-h}-1\right)\le1+2\delta .
\] Containment forces \(1/(1-h)\le1+2\delta\). In particular \(\delta\ge h/2\), which also holds for \(\delta\ge1/6\). This proves optimality of the order. \(\square\)

\subsection{References}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  P. Haim-Kislev, \href{https://arxiv.org/pdf/1712.03494}{On the symplectic size of convex polytopes}, arXiv 1712.03494v3, Corollary 1.2, Geom. Funct. Anal. 29 (2019), 440--463.
\item
  D. Goel, \href{https://hexagonmath.org/pdf/2612.10900v1}{Viterbo's Inequality Survives for the Ekeland--Hofer--Zehnder Capacity of Every Stretched or Skewed Cube}, Hexagon 2612.10900v1, (2.1), Lemma 2.1 and Theorems 1.1--1.2. The four-pair equality statement in the discussion uses {[}2{]}. The proof of Theorem 1 uses only the external capacity formula {[}1{]}.
\end{enumerate}

Theorem 1 concerns exactly five opposite facet pairs and imposes no relation on the maximal minors. The proof does not address arbitrary numbers of facet pairs.

AI tools used: ChatGPT
\end{document}